\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1.14in]{geometry}
\usepackage{microtype,enumitem,booktabs,array}
\usepackage[hidelinks,
 pdftitle={On the Approximate t-Wise Independence of MiMC},
 pdfauthor={Angelos Pelecanos, Stefano Tessaro, Vinod Vaikuntanathan}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_q}
\newcommand{\R}{\mathbb R}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HS}{\mathrm F}
\newcommand{\En}{\mathcal E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathsf P}
\newcommand{\mt}{\mathsf M}
\newcommand{\law}{\mathcal L}
\newcommand{\rnd}{\mathsf R}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}
\crefname{thm}{theorem}{theorems}
\crefname{lem}{lemma}{lemmas}
\crefname{prop}{proposition}{propositions}
\Crefname{thm}{Theorem}{Theorems}
\Crefname{lem}{Lemma}{Lemmas}
\Crefname{prop}{Proposition}{Propositions}

\title{On the Approximate $t$-Wise Independence of MiMC}
\author{\href{https://orcid.org/0009-0005-6329-1786}{Angelos Pelecanos} \\ UC Berkeley \and
\href{https://orcid.org/0000-0002-3751-8546}{Stefano Tessaro} \\ University of Washington \and
\href{https://orcid.org/0000-0002-2666-0045}{Vinod Vaikuntanathan} \\ MIT and RESI}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $\F$ be a field of $q$ elements, where $q\equiv2\pmod3$.
We study cubic MiMC with independent uniform round keys.
In each round, we sample a single key $K\in\F$ and apply
$x\mapsto(x+K)^3$ to all inputs. How many rounds does it take for
the outputs on any $t$ distinct inputs to be $\eps$-close in total
variation distance to those of a uniformly random permutation,
for a given error $0<\eps<1$?

We show that
\[
                     O\!\left(t\log q+\log(1/\eps)\right)
\]
rounds suffice. For every fixed $0<\beta<1/4$, our bound holds for
all sufficiently large prime powers $q\equiv 2\pmod 3$, all
$1\le t\le q^\beta$ and all $0<\eps<1$. For some absolute
$\beta_0>0$, the same round bound holds for every prime power $q\equiv2\pmod3$
and $1\le t\le q^{\beta_0}$. For fields with a suitable additive
subgroup, the exponent can be taken arbitrarily close to $1/3$.

Our main technical result is a constant spectral gap for a
symmetrization of two rounds of MiMC. We show how to compare the gap
at different tuple lengths by arranging the values of an eigenfunction
in a matrix and studying the correlations of its rows and columns.
The key estimate specific to MiMC bounds how much the images of a
sample of field elements reveal about the images of the remaining
elements. We prove it by counting incidences over a quadratic
extension of $\F$.
\end{abstract}

\newpage
\tableofcontents
\newpage

\section{Introduction}

How many rounds of a block cipher suffice for its outputs on $t$ distinct
inputs to be nearly uniform, subject to the outputs being distinct?
We study this question for the cubic permutation used in MiMC.
Albrecht, Grassi, Rechberger, Roy and Tiessen~\cite{mimc} introduced
MiMC to minimize the number of multiplications needed to evaluate a
block cipher. Its round function adds a key and cubes the result.

Following Liu, Tessaro and Vaikuntanathan~\cite{ltv}, we sample the
round keys independently and uniformly, using the same keys for all
$t$ inputs. We can thus absorb fixed round constants into the keys.
The original MiMC schedule reuses a single master key and is outside
the scope of our result.

\subsection{Our Result}

We call a prime power $q$ \emph{admissible} if $q\equiv 2\pmod 3$.
Cubing then permutes the field $\F$ of $q$ elements since $\gcd(3,q-1)=1$.
For an integer $r\ge0$, let $K_1,\ldots,K_r$ be independent and uniform
in $\F$. For $a,x\in\F$, define one round $\rnd_a$ and the cipher $F_r$ by
\[
 \rnd_a(x)=(x+a)^3,\qquad F_r=\rnd_{K_r}\circ\cdots\circ\rnd_{K_1}.
\]
Here $F_0$ is the identity. There is no final key addition.

For $1\le t\le q$, let $\Omega_t$ be the set of ordered $t$-tuples of
distinct field elements. Its uniform distribution $\pi_t$ is the output
distribution of a uniform random permutation on any $t$ distinct inputs.
Write $\law(X)$ for the probability distribution of a random vector $X$.
The total variation distance between distributions $\mu,\mu'$ on a
finite set $S$ is $\|\mu-\mu'\|_{\TV}=\tfrac12\sum_{y\in S}|\mu(y)-\mu'(y)|$.
For $0<\eps<1$, we say $F_r$ is \emph{$\eps$-close to $t$-wise independent}
if its worst-case error $d_t(r)$ satisfies
\begin{equation}\label{eq:tv}
 d_t(r):=\max_{(x_1,\ldots,x_t)\in\Omega_t}
 \left\|\law\big(F_r(x_1),\ldots,F_r(x_t)\big)-\pi_t\right\|_{\TV}\le\eps.
\end{equation}
The randomness in~\eqref{eq:tv} is over the round keys. All logarithms are natural.

\begin{thm}[Main theorem]\label{thm:main}
There exist absolute constants $C_0,\beta_0>0$ such that for every
admissible prime power $q$, every integer $1\le t\le q^{\beta_0}$ and
every $0<\eps<1$, cubic MiMC with independent uniform round keys is
$\eps$-close to $t$-wise independent after any integer number of rounds
\begin{equation}\label{eq:rounds}
                  r\ \ge\ C_0\left(t\log q+\log\frac1\eps\right).
\end{equation}
In each of the following ranges there are constants $C,Q>0$ such that
the same conclusion holds for all integers $1\le t\le q^\beta$ and
all $0<\eps<1$ with $C$ in place of $C_0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=3pt]
    \item Fix $0<\beta<1/4$. The bound holds for every admissible
    $q\ge Q$, where $C,Q$ depend only on $\beta$.
    \item Fix $0<\beta<1/3$ and $\nu>0$. The bound holds for every
    admissible $q\ge Q$ for which there exists an additive subgroup
    $H\le(\F,+)$ satisfying
    \begin{equation}\label{eq:sub}
          q^{\beta+\nu}\le |H|,\qquad q^\beta |H|^2\le q^{1-\nu},
    \end{equation}
    where $C,Q$ depend only on $\beta,\nu$.
\end{enumerate}
\end{thm}

In particular, we can take $\eps=q^{-t}$ and still use $O(t\log q)$
rounds. Part~(i) allows, for instance, $t\le q^{0.24}$ for all
sufficiently large admissible fields. The exponent $\beta_0$ for all
fields is implicit. We explain its dependence on the threshold $Q$
in \Cref{sec:mainproof}.

To see when part~(ii) applies, write $q=p^d$ for a prime $p$. An additive
subgroup of $\F$ is a linear subspace over the prime field $\mathbb F_p$.
If its dimension is $s$, its size is $p^s$, so \eqref{eq:sub} is equivalent
to $\beta+\nu\le s/d\le (1-\beta-\nu)/2$. For example, if $3\mid d$,
we can take $s=d/3$ and $\nu=1/3-\beta$ for every fixed $0<\beta<1/3$.

\subsection{Related Work}

Liu, Tessaro and Vaikuntanathan~\cite[\S3]{ltv} studied pairwise
independence for cubing over binary fields of odd degree. Their
higher-order results for a family of choices of round permutation leave
open the behavior of the specific, fixed cube. For $q=2^d$ with odd
$d\ge3$, Beyne, Leander and Sch\"utt~\cite[Theorem~1 and Fig.~3]{bls}
consider $m$ cubes followed by an independent final key addition.
They bound the pairwise error by $q^{-(m-1)/2}$. Applying one more
fixed cube preserves total variation and gives exactly $m+1$ rounds
in our convention.
Our focus is the dependence on growing $t$.

Pelecanos~\cite[Ch.~4]{thesis} studied the prime-field problem by
character sums. The erratum on p.~16 of the corrected thesis withdraws
the earlier linear-round claim. We use a different argument.
The viewpoint of a walk on ordered tuples has precedents in the study
of almost independent permutations, including the work of Brodsky and
Hoory~\cite{bh}. Liu, Pelecanos, Tessaro and Vaikuntanathan~\cite{lptv}
analyzed related walks for networks with random secret substitution
boxes. Jain et al.~\cite{inverse} studied the walk for the inverse
permutation and singled out MiMC as a natural case for further study.

\subsection{Overview of the Proof}

\paragraph{From the number of rounds to a spectral gap.}
Each round acts on all $t$ inputs together, giving a Markov chain on
$\Omega_t$. Suppose every two rounds reduce the root mean square
of any mean-zero function under $\pi_t$ by a constant factor. Starting
from one tuple costs us a factor of at most $\sqrt{|\Omega_t|}$ in
the bound on total variation distance. Since $|\Omega_t|\le q^t$,
$O(t\log q)$ rounds suffice to bring this distance below a constant.
A constant number of additional rounds halves the resulting error
bound. It remains to prove a constant spectral gap for the
symmetrization of two rounds, uniformly over the stated range of $t$.

\paragraph{What if the gap decreases?}
Let $g_k$ denote the gap of this symmetrization on $k$-tuples.
If $g_k<g_{k-1}$, we can find
an eigenfunction $f$ witnessing this drop. It averages to zero in
each of its $k$ coordinates. This makes it difficult to relate $g_k$
to the earlier gaps. The most natural way of obtaining a function of
fewer coordinates, namely averaging out one of them, gives us the
zero function.

Our idea is to retain correlations. Extend $f$ by zero to tuples with
repeated entries. For two $(k-1)$-tuples $x,y$, let $\E_z$ average over
a uniform field element $z$ appended to either tuple. Even if
$\E_z f(x,z)=0$ for every $x$, the correlation
$\E_z[f(x,z)f(y,z)]$ can be large. The difficulty is that the two
arguments $x,y$ together may involve more labels than $f$ itself.
We arrange the values of $f$ in a matrix. To form a row we pick
one label from each of several pairs. A column specifies the remaining
coordinates. This choice has a useful consequence. Averaging out
one label in a pair erases exactly half the rows and leaves the other
half unchanged.

We use the positive square roots of the row and column Gram matrices
to measure both correlations. An inequality of Kittaneh~\cite{kittaneh}
controls how much the two matrices change under the walk. A weighted
inequality controls their dependence on the labels. We add the same
small positive constant to each gap and choose the length $k$ minimizing
the ratio of this shifted gap to a positive decreasing function of the
length. By giving slightly different weights to the row and
column correlations we obtain a strict improvement at this minimizing
length, provided we can rule out one possibility.

\paragraph{What could go wrong?}
A correlation may depend only on which labels coincide. Such a
correlation is unchanged under \emph{every} permutation. Its energy
is zero and it tells us nothing about the spectral gap. To bound this
part we reveal the images of a sample of labels under the walk. We
then take two independent walks conditioned on this information.
The fewer additional labels on which they agree, the smaller the
contribution of these invariant correlations. The same estimate lets
us start the argument at every fixed length.

\paragraph{Where does cubing enter?}
We bound agreement by bounding the probability of prescribed outputs
on a longer tuple. The main point is that we can do so in a number
of steps linear in the length $h$ of that tuple. If the walk places
too much mass on a small set, we interpolate a polynomial vanishing
on a suitable enlargement of the set. We count its zeros on curves
obtained by translating and taking cube roots. Eliminating the cube
roots appears to cost a factor of $3^h$. We pass to a quadratic
extension and count all $3^h$ choices together. The same factor then
occurs in the number of choices we average over, and cancels.

\paragraph{Organization.}
We give the reduction to a spectral gap in \Cref{sec:tv,sec:mainproof}.
Sections~\ref{sec:field} and~\ref{sec:spread} establish the required
finite-field estimate. In \Cref{sec:agree} we use it to bound agreement
and prove a gap for fixed lengths. Sections~\ref{sec:matrix}
through~\ref{sec:end} give the comparison for growing lengths.

\section{Preliminaries}\label{sec:tv}

We use $t$ for the target tuple length and $k$ for a length that may
vary in the proof. For nonnegative integers $a,j$, the falling
factorial $(a)_j=a(a-1)\cdots(a-j+1)$ counts ordered selections of
$j$ distinct objects from $a$ objects. Thus $(a)_0=1$ and $(a)_j=0$
if $j>a$. A map on $\F$ acts coordinatewise on tuples. In particular
$x+a$ adds $a$ to every entry of $x$. We write $\E$
for expectation and $\E_{x\in S}$ for the uniform average over a finite
nonempty set $S$. Throughout the proof, $q$ is admissible. Tuple
lengths, numbers of rounds and numbers of steps are integers.

\subsection{The MiMC Markov Chain}

\begin{definition}[The walk on distinct tuples]
For $1\le k\le q$, let
\[
    \Omega_k=\{(x_1,\ldots,x_k)\in\F^k:x_i\ne x_j\text{ for }i\ne j\},
    \qquad N_k=|\Omega_k|=(q)_k .
\]
Write $\pi_k$ for the uniform distribution on $\Omega_k$. The transition
operator of one round on real-valued functions on $\Omega_k$ is
\[
                 \PP_k f(x)=\E_{a\in\F} f(\rnd_a x).
\]
\end{definition}
In $L^2(\Omega_k,\pi_k)$ we use $\ip f g=\E_{\pi_k}[fg]$ and
$\|f\|_2^2=\ip f f$. A function is \emph{centered} if $\E_{\pi_k}f=0$.
Write $T^*$ for the adjoint of an operator $T$ and $\|T\|_0$ for its
operator norm on centered functions. Since every $\rnd_a$ is a permutation,
$\pi_k$ is stationary. Both $\PP_k$ and $\PP_k^*$ preserve centered
functions and are contractions.

\paragraph{Why two rounds?}
One round gives a uniform output on any single input. On two inputs,
however, the outputs $y_i=(x_i+a)^3$ determine the difference of the
inputs. Writing $\mathcal C(x)=x^3$, we have
\[
                  \mathcal C^{-1}(y_1)-\mathcal C^{-1}(y_2)=x_1-x_2 .
\]
When $q>2$ and $k\ge2$, choose a nonconstant function $h$ of mean zero
on $\F^\times=\F\setminus\{0\}$ and set
$f(y)=h(\mathcal C^{-1}(y_1)-\mathcal C^{-1}(y_2))$.
Then $\PP_k f(x)=h(x_1-x_2)$. Both differences are uniform on
$\F^\times$ under $\pi_k$. Thus $f$ is centered and
$\|\PP_k f\|_2=\|f\|_2$. We will instead work with two rounds.

\begin{definition}[Two-round squared singular gap]\label{def:gap}
We define
\begin{equation}\label{eq:gap}
 g_k=1-\|\PP_k^2\|_0^2
 =1-\sup_{\substack{f\ne0\\ \E_{\pi_k} f=0}}
      \frac{\sum_{x\in\Omega_k}(\PP_k^2 f(x))^2}
           {\sum_{x\in\Omega_k}f(x)^2}.
\end{equation}
\end{definition}

\subsection{Symmetrizing Two Rounds}

Following the multiplicative reversibilization of a Markov
chain~\cite{fill}, define the self-adjoint positive semidefinite
operator $\mt_k=\PP_k^2(\PP_k^2)^*$. We omit the subscript $k$ when
the length is clear. To describe one step of $\mt_k$, put $T_a x=x+a$
and write $L_{a,b}=\rnd_b\circ\rnd_a$. The adjoint of pullback by
a permutation is pullback by its inverse. Thus
\[
   (\mt_k f)(x)=\E_{a,b,c,d} f\big(L_{c,d}^{-1}(L_{a,b}(x))\big)
\]
for independent uniform $a,b,c,d\in\F$. The two outer cubings cancel, leaving
\[
 L_{c,d}^{-1}\circ L_{a,b}
     = T_{-c}\circ\mathcal C^{-1}\circ T_{b-d}\circ\mathcal C\circ T_a .
\]
The shifts $a,b-d,-c$ are independent and uniform. Renaming them
$a,b,d$ gives the random permutation for one \emph{step} of this walk,
\begin{equation}\label{eq:step}
      \sigma_1(x)=\mathcal C^{-1}\big((x+a)^3+b\big)+d,
           \qquad a,b,d\ \text{independent and uniform in }\F .
\end{equation}
We reserve \emph{round} for the original cipher operation $\rnd_a$.

For later use let $Af=\E_{a\in\F} f\circ T_a$ and $Uf=f\circ\mathcal C$.
Averaging over translations is an orthogonal projection and cubing
acts by an orthogonal matrix. Setting $S=AUA$ gives
\begin{equation}\label{eq:factor}
       \PP=AU,\qquad \PP^2=SU,\qquad \mt=SS^* .
\end{equation}
The largest eigenvalue of $\mt_k$ on the mean-zero subspace is
$\|\PP_k^2\|_0^2=1-g_k$. Write $\Id$ for the identity operator and
$\Var_{\pi_k}(f)=\|f-\E_{\pi_k}f\|_2^2$ for the variance.
For $x$ uniform on $\Omega_k$ and an independent step $\sigma_1$,
the energy $\En(f)$ satisfies
\begin{equation}\label{eq:poin}
 \En(f):=\tfrac12\E_{x,\sigma_1}(f(\sigma_1 x)-f(x))^2
       =\ip f{(\Id-\mt_k)f}\ \ge\ g_k\Var_{\pi_k}(f).
\end{equation}
The equality follows by expanding the square and using stationarity.
The inequality follows from the spectral theorem and is tight on a
centered eigenfunction for $1-g_k$.

\paragraph{Functions of a permutation.}
Equivalently, fix $k$ distinct labels and evaluate a uniform permutation
$\rho$ at them. The resulting tuple is uniform on $\Omega_k$, since
each tuple has $(q-k)!$ extensions. Pulling back a function of the
tuple to a function of $\rho$ preserves both variance and energy, with
a step acting by $\rho\mapsto\sigma_1\circ\rho$. Conversely any function
depending on at most $k$ specified images can be written this way
by adding unused labels. Thus $g_k$ is also the best constant in
\eqref{eq:poin} for all such functions of a permutation. These classes
are nested as $k$ increases, so $g_{k+1}\le g_k$ for $1\le k<q$.
Since a single input is uniform after one round, $g_1=1$.
With the convention $g_0=1$ we obtain
$1=g_0=g_1\ge g_2\ge\cdots\ge g_q\ge0$.

\begin{lem}[Cancellation at a strict drop]\label{lem:cancel}
Let $2\le k\le q$. Suppose $g_k<g_{k-1}$ and $f$ is a centered eigenfunction of $\mt_k$
with eigenvalue $\lambda=1-g_k$. Extend $f$ by zero to tuples with
repeated entries. For every $1\le i\le k$, fixing all other entries gives
\[
       \sum_{z\in\F} f(x_1,\ldots,x_{i-1},z,x_{i+1},\ldots,x_k)=0 .
\]
\end{lem}
\begin{proof}
Let $A_i f$ be the average of $f$ over the $q-k+1$ valid completions
of position $i$. Each permutation maps the completions of a tuple
bijectively to those of its image. Hence
$A_i\mt_k=\mt_{k-1}A_i$. Uniform completions of a uniform
$(k-1)$-tuple give a uniform $k$-tuple, so $A_i f$ is centered.
It satisfies $\mt_{k-1} A_i f=\lambda A_i f$ and must vanish since
$\lambda>1-g_{k-1}$. The stated sum is $(q-k+1)A_i f$ for distinct
fixed entries and zero by definition otherwise. This is the projection
of eigenfunctions along fibers used, for example, by
Morris~\cite[Proposition~1]{morris}.
\end{proof}
From now on, we normalize such an eigenfunction by
$\E_{x\in\F^k} f(x)^2=1$, with independent uniform coordinates.
Equivalently, $\sum_{x\in\Omega_k} f(x)^2=q^k$, so
$\E_{\pi_k} f^2=q^k/N_k$. The eigenfunction equation also holds for
the zero extension on $\F^k$, because every step preserves collisions.

\section{Proof of the Main Theorem}\label{sec:mainproof}

We now show that $O(t\log q+\log(1/\eps))$ rounds of cubic MiMC with
independent uniform round keys suffice for $\eps$-approximate
$t$-wise independence. We use the following technical result, proved
in Sections~\ref{sec:field} through~\ref{sec:end}.

\begin{prop}[Uniform contraction]\label{prop:gap}
In each range \textup{(i)} or \textup{(ii)} of Theorem~\ref{thm:main}
there are $0<c<1$ and $Q$ with the indicated parameter dependence such
that $g_k\ge c$ for $q\ge Q$ and $1\le k\le q^\beta$.
Equivalently, for every $f:\Omega_k\to\R$ with $\sum_x f(x)=0$,
\begin{equation}\label{eq:energy}
 \sum_{x\in\Omega_k}\left(\frac1{q^2}\sum_{a,b\in\F}
 f\!\left(\big(((x_i+a)^3+b)^3\big)_{i=1}^k\right)\right)^2
 \le (1-c)\sum_{x\in\Omega_k}f(x)^2 .
\end{equation}
\end{prop}

The finite-sum formulation follows from \eqref{eq:gap} by canceling
the uniform weights. It makes explicit that the same two keys $a,b$
are used in all $k$ positions.

\begin{lem}[From two rounds to total variation]\label{lem:tv}
If $g_t\ge c>0$, then for every $r\ge0$,
\[
    4d_t(r)^2\le N_t\exp\big(-c\lfloor r/2\rfloor\big).
\]
\end{lem}
\begin{proof}
Fix $x\in\Omega_t$. Let $\mu_j$ be the law after $j$ rounds from $x$
and set $v_j(y)=\mu_j(y)-1/N_t$. We use the standard $L^2$ argument
for nonreversible chains~\cite[\S2]{fill}. Write $T=\PP_t^2$.
Uniformity of $\pi_t$ makes the adjoint the transpose, so by
stationarity $v_{j+2}=T^*v_j$ in column notation.

To see the contraction on distributions directly, put $v=v_j$ and
$w=T^*v$. Both are centered. By adjointness, Cauchy--Schwarz and
\eqref{eq:gap},
\[
 \left(\sum_y w(y)^2\right)^2
 =\left(\sum_y (Tw)(y)v(y)\right)^2
 \le (1-c)\left(\sum_y w(y)^2\right)\left(\sum_y v(y)^2\right).
\]
If $w\ne0$, divide by $\sum_y w(y)^2$. The resulting bound also holds
when $w=0$. Since $1-c\le e^{-c}$ and $\sum_y v_0(y)^2=1-1/N_t\le1$,
iteration over $m$ pairs gives $\sum_y v_{2m}(y)^2\le e^{-cm}$.
Hence
\[
 4\|\mu_{2m}-\pi_t\|_{\TV}^2
   =\left(\sum_y |v_{2m}(y)|\right)^2
   \le N_t\sum_y v_{2m}(y)^2\le N_t e^{-cm}.
\]
A further round averages permutations of $v_{2m}$ and cannot increase
its $\ell^1$ norm by the triangle inequality. Set $m=\lfloor r/2\rfloor$
and maximize over $x$ to obtain the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:gap} at $k=t$. Since $N_t\le q^t$,
Lemma~\ref{lem:tv} shows that it suffices to have
\begin{equation}\label{eq:explicit}
          c\lfloor r/2\rfloor\ \ge\ t\log q+2\log(1/\eps).
\end{equation}
Indeed, this condition gives $4d_t(r)^2\le\eps^2$.
Let $L=t\log q+\log(1/\eps)\ge\log 2$ and put
$C_*(c)=4/c+2/\log 2$. If $r\ge C_*(c)L$, then
\[
 2\lfloor r/2\rfloor\ge r-1\ge 4L/c,
 \qquad
 c\lfloor r/2\rfloor\ge 2L\ge t\log q+2\log(1/\eps).
\]
This proves both large-field assertions with $C=C_*(c)$.

For the all-field assertion, take $\beta=0.24$ in part~(i) and let
$C,Q$ be the resulting constants. Set
\[
 Q_*=\max\{Q,2\},\quad
 \beta_0=\min\{0.24,\log 2/\log Q_*\},\quad
 C_0=\max\{C,4+2/\log 2\}.
\]
If $q\ge Q$, then $q^{\beta_0}\le q^{0.24}$ and part~(i) applies.
If $q<Q$, then $q^{\beta_0}<Q_*^{\beta_0}\le2$, so $t=1$.
One round already makes the output uniform, giving $g_1=1$.
The same calculation with $c=1$ therefore applies, since
$C_0\ge C_*(1)$. All constants in this last assertion are absolute.
\end{proof}

\section{An Incidence Bound for the Cubic Walk}\label{sec:field}

We fix one of the two ranges (i) and (ii) in Theorem~\ref{thm:main}.
For a tuple length $1\le h\le q$ and an integer $n\ge0$, write
$\mt_h^n(x,y)$ for the probability of reaching $y$ from $x$ in $n$
steps of the reversible walk. Let
\[
    p_h(n)=\max_{x,y\in\Omega_h}\mt_h^n(x,y).
\]
We will bound this probability uniformly over the starting and ending tuples.

\begin{prop}[Spreading in linear time]\label{prop:heat}
There exists $0<\delta\le 1/4$, depending only on the range parameters,
such that for every $A_0\ge1$ and every $\eta>0$ there are constants
$C_1,C_2,Q,h_0$ with the following property. For every $q\ge Q$ in
the range and every $2\le h\le A_0q^\beta$, there is an integer
$0\le n\le C_1h$ such that
\begin{equation}\label{eq:heat}
    q\,p_h(n)^{1/h}\le \min\{C_2e^{\eta h},q^{1-\delta}\}.
\end{equation}
For $h\ge h_0$ the same bound holds with $C_2$ replaced by one.
\end{prop}

For fixed $h$ this gives an upper bound of $O_h(q^{-h})$ on the
probability of any particular outcome. As $h$ grows, we still save a
factor of $q^\delta$ per coordinate. It will be important that we can
choose $\eta$ arbitrarily small after fixing $\delta$.

We will use the fact that a translation moves an entire tuple along a
line, whereas applying the inverse cube after a translation moves the
tuple along a curve. A curve can lie entirely in the zero set of a polynomial.
We therefore count incidences by assigning each one to either a
point or a curve, and bound both counts. In Section~\ref{sec:spread}
we choose the polynomial to vanish wherever the walk puts too much mass.

\subsection{Translation Lines and Cube-Root Curves}

For $x\in\Omega_h$, its translation line is
$[x]=\{x+c:c\in\F\}$. Since $q\equiv2\pmod 3$, the polynomial $X^2+X+1$ has
no root in $\F$. Let $\omega$ be a root in the quadratic extension
$E=\F(\omega)$ and let $\mu=\{1,\omega,\omega^2\}$. This extension
allows us to consider all three cube roots of a nonzero element of
$\F$ at the same time. Products of vectors are coordinatewise.

Fix a nonzero polynomial $F\in E[X_1,\ldots,X_h]$ of total degree $d$.
An \emph{incidence} is a choice of $x\in\Omega_h$, $a\in\mu^h$,
$Y\in E^h$ and $z\in\F$ such that $F(p)=0$ for $p=ax+Y$.
We associate two descriptions with each incidence,
\begin{equation}\label{eq:descriptions}
    \text{left } (u,a,W)=(x-z,a,Y+az),
    \qquad
    \text{right } (Y,z,[x^3]).
\end{equation}
If we fix the left description and vary $z$, the point $p=au+W$
stays fixed. If we fix the right description, we can vary the point
$x^3$ on its line and choose $a$ independently in each coordinate.

\begin{lem}[Incidence bound]\label{lem:inc}
We can assign each incidence to one of its two descriptions so that
every left description receives at most $3h$ incidences and every
right description receives at most $3^h d$ incidences.
\end{lem}

Our argument uses a tangent space at each zero of $F$, as in the
polynomial method for joints of lines~\cite{kss}. A curve may lie
entirely in the zero set. To deal with this possibility we use the
lowest nonzero coefficient of a perturbation, an idea related to
Zhang's definition of intersection multiplicity for
lines~\cite[\S3]{zhang}. We give the details for the curves that arise
here.

\begin{proof}
If some $x_i$ vanishes, we assign the incidence to the left.
Otherwise the curve through $p$ obtained by varying $x^3$ along
its line has tangent vector $T$ given by $T_i=a_i/(3x_i^2)$.
Let $B=(B_1,\ldots,B_h)$, $\tau$ and $s$ be indeterminates.
Since $F(p+B)$ is a translate of a nonzero polynomial,
$F(p+\tau B)$ is nonzero. Write
\[
    F(p+\tau B)=\tau^m H(B)+\text{terms of higher degree in }\tau,
    \qquad H\ne0 .
\]
Here $H$ is homogeneous of degree $m\ge1$ since $F(p)=0$. Assign the
incidence to the left if
\begin{equation}\label{eq:tangent}
    H(B+sT)=H(B)
\end{equation}
as a polynomial identity in $B,s$, and to the right otherwise.
At a smooth point this simply tests whether $\nabla F(p)\cdot T=0$.
The polynomial identity also makes sense at singular points.

\paragraph{The left description.}
Fix $u,a,W$. Then $p$ and $H$ are fixed. The vectors satisfying
\eqref{eq:tangent} form an $E$-linear subspace, since we can compose
translations and rescale $s$. The subspace is proper. Indeed,
invariance in every coordinate direction would let us set the
coordinates of $B$ to zero one at a time without changing $H$.
Choose a nonzero linear functional with coefficients $w_1,\ldots,w_h$
annihilating this subspace.
At most $h$ choices of $z$ make some $x_i=u_i+z$ zero.
For all other left assignments we have
\[
    \sum_{i=1}^h\frac{w_i a_i}{(u_i+z)^2}=0.
\]
Clearing denominators gives a polynomial of degree at most $2h-2$.
It is nonzero, since substituting $z=-u_i$ for any $i$ with
$w_i\ne0$ leaves just one nonzero term. This proves the left bound.

\paragraph{The right description.}
Fix $Y,z$ and a line with representative $v\in\Omega_h$. For
indeterminates $X=(X_1,\ldots,X_h)$, consider the polynomial
\[
    \prod_{\xi\in\mu^h} F(\xi X+Y+\tau B).
\]
Multiplying any one coordinate of $X$ by $\omega$ permutes the
factors. Hence the product is a polynomial in $X_1^3,\ldots,X_h^3$
with coefficients in $E[B,\tau]$. Substitute $X_i^3=v_i+c$ and
denote the result by $J(c,B,\tau)$. Its degree in $c$ is at most
$3^h d$. Moreover, the coefficient of $\tau^{3^h d}$ is the
$3^h$-th power of the degree-$d$ homogeneous part of $F(B)$.
Thus $J$ is nonzero even if the curve lies in the zero set of $F$.

Let $J_*(c,B)$ be the coefficient of the lowest power of $\tau$
with nonzero coefficient in $J$. Fix $c_0\in\F$ and let $x\in\Omega_h$
be the unique tuple with $x^3=v+c_0$. If any $x_i$ vanishes, no
incidence at $c_0$ is assigned to the right. Otherwise, put $c=c_0+s$
and choose formal power series in $E[[s]]$ satisfying
\[
    X_i(s)^3=v_i+c_0+s,\qquad
    X_i(s)=x_i+\frac{s}{3x_i^2}+O(s^2).
\]
Indeed, after the constant term, the coefficient of $s^r$ in $X_i(s)^3$
is $3x_i^2$ times the new coefficient of $X_i(s)$ plus a polynomial in
earlier ones. We can divide by $3x_i^2$ since $x_i\ne0$ and the
characteristic is different from three.
Here $O(s^2)$ denotes a multiple of $s^2$. Substituting $c_0+s$ for
$c$ is injective. Since the coefficient ring $E[[s]][B]$ is an
integral domain, $J_*(c_0+s,B)$ is the product of the lowest nonzero
coefficients in $\tau$ of the individual factors.

Consider the factor $F(aX(s)+Y+\tau B)$ for a right assignment $a$.
At $s=0$ it starts with $\tau^m H(B)$. Suppose its lowest nonzero
coefficient in $\tau$ remains nonzero at $s=0$. Then the lowest
power of $\tau$ is $m$, and its coefficient specializes to $H(B)$.
Set $s=\tau u$ for a new indeterminate $u$. The coefficient of
$\tau^m$ must still be $H(B)$, since terms involving $s$ in that
coefficient now contribute only to higher powers of $\tau$.
On the other hand,
\[
 aX(\tau u)+Y+\tau B=p+\tau(B+uT)+O(\tau^2),
\]
so the same coefficient is $H(B+uT)$. This contradicts the failure
of~\eqref{eq:tangent}. Thus each right assignment contributes a
factor of $s$ to the lowest nonzero coefficient. If there are $e(c_0)$
such assignments at $c_0$, then $s^{e(c_0)}$ divides $J_*(c_0+s,B)$.

Fix one nonzero coefficient $P(c)$ of $J_*$ as a polynomial in $B$.
Taking that coefficient in the divisibility statement shows that
$(c-c_0)^{e(c_0)}$ divides $P(c)$ for every $c_0\in\F$. Consequently
$\sum_{c_0\in\F}e(c_0)\le\deg P\le 3^h d$.
\end{proof}

For a fixed right description there are $q3^h$ candidate pairs
$(x,a)$, counting choices of $a$ separately. At most a fraction $d/q$
of these candidates give incidences assigned to the right. Thus the
factor $3^h$ in the degree bound disappears.

\subsection{A Distribution of Offsets}\label{sec:offsets}

The walk itself uses the unique cube root in $\F$. To make use of
all choices of $a$ in the incidence bound, we introduce an auxiliary
offset $Y$ in $E^h$. The left description uses $Y+az$ and the right
one uses $Y$. We want the two corresponding weights to have large
overlap for many shifts $z$, while keeping their support small.
In this subsection and Section~\ref{sec:spread} we use counting measure,
so $\ip f g=\sum_x f(x)g(x)$ and $\|f\|_2^2=\sum_x f(x)^2$.
Write $\supp f=\{x:f(x)\ne0\}$ for the support of $f$ and $\one_B$ for
the indicator of a set $B$.

\begin{lem}[Offsets with large overlap]\label{lem:tent}
Let $0<\alpha\le 10^{-3}$, $2\le h\le\alpha q/1000$ and
$s=\lceil192h/\alpha\rceil$. We can take $D_h=h^4$ or, if there is
an additive subgroup $H$ of size at least $256h/\alpha+1$, we can
take $D_h=h|H|^2$. In either case there are a set $S_0\subseteq\F$
of size at least $s$ and a nonnegative unit vector $\psi$ on $E^h$
such that
\begin{equation}\label{eq:tent}
  \begin{aligned}
    \sum_{Y\in E^h}\psi(Y+az)\psi(Y)&\ge\tfrac12
       &&(a\in\mu^h,\ z\in S_0),\\
    |\supp\psi|&\le\left(\frac{3\cdot10^8 D_h}{h\alpha^2}\right)^h .
  \end{aligned}
\end{equation}
\end{lem}

\begin{proof}
In the basis $1,\omega$ of $E$ over $\F$, each entry of $az$ has
both coordinates in $\{0,z,-z\}$ since $\omega^2=-1-\omega$.
For the subgroup bound take $S_0=H$ and let $\psi$ be the normalized
indicator of $H^{2h}$ in these coordinates. The overlap is one and
the support has size $|H|^{2h}$.

For the general bound, write $p$ for the characteristic of $\F$.
Since $1<s\le q$, we can choose an $\mathbb F_p$-subspace $V$ of
size $v$ with $v<s\le pv$ and an element $e\in\F\setminus V$.
Put
\[
    L=\lceil s/v\rceil,\quad S_0=V+\{0,\ldots,L-1\}e,\quad
    R=4L(\lfloor\sqrt h\rfloor+1).
\]
The $L$ cosets are distinct since $L\le p$, so $s\le |S_0|=Lv<2s$.
We smooth the indicator of a longer sequence of cosets by setting
\[
    B=V+\{0,\ldots,R-1\}e,\qquad
    f(x)=\sum_{j=0}^{R-1}\one_B(x+je).
\]
Summing over $x$ gives $\sum_x f(x)=R|B|$. Each point of $\supp f$
lies in $V+ie$ for some $-(R-1)\le i\le R-1$, so
$\supp f\subseteq B\cup(B-Re)$ even when $R>p$.
By Cauchy--Schwarz, $\|f\|_2^2\ge R^2|B|/2$. On the other hand,
\[
    f(x+e)-f(x)=\one_B(x+Re)-\one_B(x),
\]
whose squared norm is at most $2|B|$. Write $z\in S_0$ as $v_0+je$
with $v_0\in V$ and $0\le j<L$. Translation invariance under $V$
and the triangle inequality give
\[
   \|f(\cdot+z)-f\|_2^2\le j^2\|f(\cdot+e)-f\|_2^2
     \le 2L^2|B|\le \frac{\|f\|_2^2}{2h},
\]
where the last inequality uses $R\ge4L\sqrt h$.
The same holds for $-z$. After normalization, the inner product of
$f$ with any such translate is at least $1-1/(4h)$.

Taking $\psi$ to be the product of $2h$ copies of $f/\|f\|_2$ gives
overlap at least $(1-1/(4h))^{2h}\ge1/2$. Finally,
$|\supp f|\le2Rv\le 32s\sqrt h$. It follows that
\[
    |\supp\psi|\le (4096hs^2)^h
       \le \left(3\cdot10^8 h^3/\alpha^2\right)^h ,
\]
where we used $\alpha s\le256h$. This proves the claim for $D_h=h^4$.
\end{proof}

\section{Spreading in a Linear Number of Steps}\label{sec:spread}

We now prove Proposition~\ref{prop:heat}. If the walk is concentrated
on a small set, we construct a low-degree polynomial that vanishes
on copies of the set multiplied by cube roots of unity and translated
by the offsets of Section~\ref{sec:offsets}. The incidence bound then
forces the squared norm of the distribution to decrease.
We will also need a preliminary estimate for short tuples, for which
starting the iteration from a point mass would take too many steps.

\subsection{Contraction above a Threshold}

\begin{lem}[Contraction above the threshold]\label{lem:drop}
Under the hypotheses of Lemma~\ref{lem:tent}, put
$V_0=(\alpha^3q/(10^{12}D_h))^h$. For every probability vector $v$
on $\Omega_h$,
\begin{equation}\label{eq:drop}
    \|v\|_2^2>\frac{1}{\alpha V_0}
       \quad\Longrightarrow\quad
    \|\mt_h v\|_2^2\le\sqrt\alpha\,\|v\|_2^2.
\end{equation}
\end{lem}

\begin{proof}
Suppose $b=\|v\|_2^2>1/(\alpha V_0)$. Recall that $S=AUA$ and
$\mt_h=SS^*$. Let $f=S^*v$ and keep only the large entries of
$\mt_h v$ by setting $w=(\mt_h v)\one_{\{\mt_h v>\alpha b\}}$.
Both $w$ and $f$ are nonnegative, translation invariant and have
squared norm at most $b$. Since $\mt_h v$ has mass one, we have
$|\supp w|\le 1/(\alpha b)<V_0$, and the discarded entries contribute
at most $\alpha b$ to its squared norm. Thus
\begin{equation}\label{eq:heavy}
     \|\mt_h v\|_2^2\le \alpha b+\ip w{Sf}
        =\alpha b+\sum_{x\in\Omega_h}w(x)f(x^3),
\end{equation}
where the equality uses $A^*=A$, $Aw=w$ and $Af=f$.

Take $\psi,S_0$ as in Lemma~\ref{lem:tent} and choose $a\in\mu^h$
and $z\in S_0$ uniformly and independently. In the following sums
$x$ ranges over $\Omega_h$ and $Y$ over $E^h$. By \eqref{eq:tent},
\begin{equation}\label{eq:weighted}
    \frac12\sum_x w(x)f(x^3)
       \le \E_{a,z}\sum_{x,Y}
       \underbrace{w(x)\psi(Y+az)}_{L}
       \underbrace{f(x^3)\psi(Y)}_{R}.
\end{equation}
Each factor has squared norm at
most $b$ in this combined measure, since $\psi$ has norm one and
cubing permutes $\Omega_h$.

\paragraph{Choosing the polynomial.}
If $L\ne0$, then $p=ax+Y=a(x-z)+(Y+az)$ belongs to
\[
    \{au+W:a\in\mu^h,\ u\in\supp w,\ W\in\supp\psi\}
\]
by translation invariance of $w$. Let $J=\lfloor\alpha q/(64h)\rfloor$.
Since $\alpha q\ge1000h$, we have $J\ge\alpha q/(128h)$. The size
of the displayed set is at most
\[
    3^h|\supp w|\,|\supp\psi|
    <\left(\frac{9\cdot10^8\alpha q}{10^{12}h}\right)^h
    <J^h.
\]
There are $J^h$ monomials in $h$ variables of individual degrees
less than $J$. Requiring a linear combination of them to vanish on
the set gives fewer homogeneous equations than unknowns. Hence
there is a nonzero polynomial $F$ vanishing on the set, of total
degree $d\le hJ\le\alpha q/64$.

\paragraph{Applying the incidence bound.}
Assign each term with $L\ne0$ in \eqref{eq:weighted} to the left or
right as in Lemma~\ref{lem:inc}. For fixed left data $(u,a,W)$ the
factor $L=w(u)\psi(W)$ is constant over $z\in S_0$. At most $3h$ of
these choices are assigned to the left, so the squared norm of $L$
on this part is at most $(3h/|S_0|)b\le\alpha b/64$.

For fixed right data $(Y,z,[x^3])$ the factor $R$ is constant on
the $q3^h$ choices of $x,a$, by translation invariance of $f$.
At most $3^h d$ of them are assigned to the right, so the squared
norm of $R$ on this part is at most $(d/q)b\le\alpha b/64$.
In both counts all choices have the same weight. Cauchy--Schwarz
on each part, using the full norm for the other factor, gives
\[
    \E_{a,z}\sum_{x,Y}LR\le 2\sqrt{\alpha b/64}\sqrt b
        =\tfrac14\sqrt\alpha\,b.
\]
Combining \eqref{eq:heavy} and \eqref{eq:weighted} now gives
$\|\mt_hv\|_2^2\le(\alpha+\sqrt\alpha/2)b\le\sqrt\alpha\,b$.
\end{proof}

\subsection{A Preliminary Bound for Short Tuples}

We can count paths directly when the tuple is short. The key
observation is that a linear dependence among the rows of the
Jacobian of the path equations puts a restriction on the first
shift of \emph{every} step.

\begin{lem}[Initial spreading]\label{lem:initial}
For every admissible $q$ and $2\le h\le q/10$,
\[
    p_h(2h)\le q^{-h}\exp(20h^2).
\]
In particular, for each fixed $h\ge2$, $2h$ steps suffice to bound
every transition probability by $O_h(q^{-h})$.
\end{lem}

\begin{proof}
Set $n=2h$ and fix $x,y\in\Omega_h$. We record the $n$ triples
$(a_i,b_i,d_i)$ of shifts and the $n+1$ states $x_0,\ldots,x_n$,
writing $x_i=(x_{i,1},\ldots,x_{i,h})$.
By \eqref{eq:step} the equations for a path from $x$ to $y$ are
\begin{equation}\label{eq:path}
    (x_{i+1,j}-d_i)^3-(x_{i,j}+a_i)^3-b_i=0,\qquad
    x_0=x,\quad x_n=y,
\end{equation}
where $0\le i<n$ and $1\le j\le h$. Each sequence of shifts determines
the path uniquely. Including the endpoints as variables, we have
$N=3n+(n+1)h$ variables and $M=nh+2h$ equations. In particular,
$N-M=5h$. We call a solution regular if the Jacobian has full row rank.

\paragraph{Paths with a row dependence.}
In a nonzero linear dependence of the Jacobian rows, write
$c_i=(c_{i,1},\ldots,c_{i,h})$ for the multipliers of the cubic
equations at step $i$. Looking at the column for $b_i$
gives $\sum_j c_{i,j}=0$. Looking at each intermediate state shows
that the contributions of the two adjacent steps agree up to sign.
More precisely, there are vectors $\lambda_0,\ldots,\lambda_n\in\F^h$
such that for every step $i$,
\begin{equation}\label{eq:variation}
    \lambda_{i,j}=3(x_{i,j}+a_i)^2c_{i,j},\qquad
    \lambda_{i+1,j}=3(x_{i+1,j}-d_i)^2c_{i,j}.
\end{equation}
The multipliers of the two endpoint constraints $x_0-x=0$ and
$x_n-y=0$ are $\lambda_0$ and $-\lambda_n$.

Since $x_i$ has distinct entries, at most one coefficient
$3(x_{i,j}+a_i)^2$ vanishes. The remaining entries of $c_i$ are
determined by $\lambda_i$, and their sum determines any missing
entry. Thus on the subspace $\sum_j c_{i,j}=0$ the map from $c_i$
to $\lambda_i$ is injective. The same holds for the map to
$\lambda_{i+1}$. If $\lambda_0=0$, forward induction forces all
multipliers to vanish. Also, $\lambda_i\ne0$ forces $c_i\ne0$
and hence $\lambda_{i+1}\ne0$. Once a nonzero $\lambda_0$ is fixed,
the current pair $(x_i,\lambda_i)$ and the three shifts determine
$x_{i+1}$ by~\eqref{eq:path}, then $c_i$ and $\lambda_{i+1}$ uniquely
by~\eqref{eq:variation} and $\sum_j c_{i,j}=0$, whenever a dependence
with these data exists.

For fixed $x_i,\lambda_i$ with $\lambda_i\ne0$, the first shift
$a_i$ must be a root of the polynomial
\[
    P(Z)=\sum_{j=1}^h\lambda_{i,j}
                  \prod_{k\ne j}(x_{i,k}+Z)^2 .
\]
Indeed, \eqref{eq:variation} gives
$P(a_i)=3(\sum_j c_{i,j})\prod_k(x_{i,k}+a_i)^2=0$, including when
one of the factors vanishes. Evaluating at $-x_{i,j}$ for any
$j$ with $\lambda_{i,j}\ne0$ shows that $P$ is nonzero. Thus there
are at most $2h$ choices for $a_i$ and at most $q^2$ choices for
$b_i,d_i$. We count these necessary conditions alone, ignoring the
remaining Jacobian columns and the target $y$. Starting with at most
$q^h$ choices of $\lambda_0$ and
repeating this argument bounds the number of nonregular paths from
above, since a path with several dependences can only be overcounted.
The resulting bound is
\[
    q^h(2h q^2)^n=(2h)^{2h}q^{5h}.
\]

\paragraph{Regular paths.}
Let $X$ denote the vector of all $N$ variables. Write $G(X)$ for
the left sides of \eqref{eq:path} after moving all terms to the left,
and $DG(X)$ for the Jacobian. For a solution $w$, form an
$M\times N$ divided-difference matrix $B_w(X)$ satisfying
\[
    G(X)-G(w)=B_w(X)(X-w),\qquad B_w(w)=DG(w).
\]
This is the determinant interpolation argument associated with
multivariate B\'ezoutians (see, e.g.,~\cite[Definition~1.1]{bezout}).
For the present equations each entry has degree at most two.
Indeed, for each cube of a linear form $u$ we use
\[
    u(X)^3-u(w)^3
    =\big(u(X)^2+u(X)u(w)+u(w)^2\big)\big(u(X)-u(w)\big).
\]
The linear terms give constant entries.

At every regular solution $w$, choose a set $I$ of $M$ columns on
which $DG(w)$ is nonsingular. Group solutions by $I$ and by their
values outside $I$. There are at most $2^Nq^{N-M}$ groups. In one
group, let $P_w(X)$ be the determinant of the columns $I$ of $B_w(X)$.
It is nonzero at $w$. For any other solution $v$ in the group,
$B_w(v)(v-w)=0$ and $v-w$ is nonzero and supported on $I$, so
$P_w(v)=0$. Evaluating at the solutions shows that these polynomials
are linearly independent. They lie in the space of polynomials in $N$
variables of total degree at most $2M$, whose monomial basis has size
$\binom{N+2M}{N}\le 2^{N+2M}$. Multiplying by the group count and using
$2^{2N+2M}\le16^N$ gives at most $16^N q^{N-M}$ regular paths.

Finally there are $q^{3n}=q^{6h}$ equally likely sequences of shifts.
Combining the two counts gives
\[
    \mt_h^{2h}(x,y)
       \le q^{-h}\big((2h)^{2h}+16^{2h^2+7h}\big)
       \le q^{-h}e^{20h^2}.
\]
For the last inequality use $2h\le e^{2h}$, $16\le e^{7/2}$ and
$h\ge2$, so each term in parentheses is at most $e^{20h^2-1}$.
\end{proof}

\subsection{Choosing the Number of Steps}

\begin{proof}[Proof of Proposition~\ref{prop:heat}]
Choose $0<\delta\le1/16$ so that $8\delta\le1-4\beta$ in case (i)
and $8\delta\le\nu$ in case (ii). Given $A_0\ge1$ and $\eta>0$, put
\[
    \gamma=\min\{\delta,\eta/8\},\qquad L=\min\{h,\log q\},\qquad
    \alpha=10^{-3}e^{-\gamma L},\qquad M=\min\{e^{\eta h},q^{1-\delta}\}.
\]
We first consider $h_0\le h\le A_0q^\beta$ with $h_0\ge2$ and $q$
large enough that
\[
    10^{24}h^4\le e^{\eta h/2},\qquad 10^{24}A_0^4\le q^\delta .
\]
The first inequality holds for every $h\ge h_0$ once $h_0$ is large
enough. The second gives
\[
    1000h/\alpha=10^6h e^{\gamma L}
       \le q^{\beta+2\delta}\le q .
\]
Thus Lemma~\ref{lem:drop} applies with $D_h=h^4$. In case (ii),
\eqref{eq:sub} gives
$256h/\alpha+1\le q^{\beta+2\delta}\le |H|$,
so we can take $D_h=\min\{h^4,h|H|^2\}$. In both cases,
\[
    D_h\le h^4,\qquad D_h\le A_0^4q^{1-8\delta}.
\]
Indeed, in case (i) use $h^4\le A_0^4q^{4\beta}$, and in case (ii)
use $h|H|^2\le A_0q^{1-\nu}$. This explains the two ranges of $\beta$.

The two bounds on $D_h$ give, respectively,
\[
 \begin{aligned}
    10^{24}D_he^{4\gamma L}
      &\le e^{\eta h/2}e^{\eta h/2}=e^{\eta h},\\
    10^{24}D_he^{4\gamma L}
      &\le q^\delta q^{1-8\delta} q^{4\delta}
       =q^{1-3\delta}\le q^{1-\delta}.
 \end{aligned}
\]
Thus $10^{12}D_h/\alpha^4=10^{24}D_he^{4\gamma L}\le M$.
Consequently the threshold $1/(\alpha V_0)$ in Lemma~\ref{lem:drop}
is at most $(10^{12}D_h/(\alpha^4q))^h\le(M/q)^h$.

By $1000h/\alpha\le q$ we have $10h\le q$. Start at any point.
After $2h$ steps the squared norm of its distribution is at most
$q^{-h}e^{20hL}$. For $h\le\log q$ this
follows from Lemma~\ref{lem:initial}, since a probability vector has
squared norm at most its largest entry. For $h>\log q$ use the trivial
bound one. While the squared norm exceeds $(M/q)^h$, each further step
multiplies it by at most $\sqrt\alpha\le e^{-\gamma L/2}$. Once below
the target, it cannot increase, since the walk averages permutations.
Either the target is reached within the next $\lceil40/\gamma\rceil h$
steps or the contraction applies at every one of those steps, giving
a squared norm at most $q^{-h}e^{20hL}e^{-20hL}\le(M/q)^h$.
Thus the bound holds at $n_0=(2+\lceil40/\gamma\rceil)h$ for every
starting point. By symmetry,
\[
    \mt_h^{2n_0}(x,y)
       =\sum_z\mt_h^{n_0}(x,z)\mt_h^{n_0}(y,z)
       \le (M/q)^h
\]
by Cauchy--Schwarz. This proves \eqref{eq:heat} with $C_2=1$ for
$h\ge h_0$.

For $2\le h<h_0$ take $n=2h$. Lemma~\ref{lem:initial} gives
$q\,p_h(n)^{1/h}\le e^{20h}\le e^{20h_0}$. We may increase $Q$
so that $10h_0\le q$ and $e^{20h_0}\le q^{1-\delta}$ for $q\ge Q$.
We may therefore take $C_1=2(2+\lceil40/\gamma\rceil)$ and
$C_2=e^{20h_0}$ for the full range of lengths.
\end{proof}

\section{What the Images of a Sample Reveal}\label{sec:agree}

For an integer $n\ge0$, let $\sigma$ be the composition of $n$
independent copies of the single step $\sigma_1$ in~\eqref{eq:step}.
Suppose we are given the images under $\sigma$ of $m\ge1$ field
elements. How well can we predict the image of
another element? To study this question, we run the walk twice,
conditioning the second walk on the images revealed by the first.

Let $W\in\F^m$ be a list of labels independent of $\sigma$, and
reveal $Y=\sigma W$. Conditional on $W,Y$, draw $\tau$ independently
from the same conditional law as $\sigma$. Equivalently, sample a
uniform sequence of $n$ shift triples among those sending $W$ to $Y$.
This retains the multiplicities of permutations induced by different
sequences. We use $\E[\,\cdot\mid W=w]$ for this experiment with any
fixed list $w$, allowing repetitions. Define
\[
       \varphi=\sigma^{-1}\tau,\qquad
       N=|\{x\in\F:\sigma x=\tau x\}|=|\{x\in\F:\varphi x=x\}|.
\]
Thus $N$ counts the fixed points of the relative permutation $\varphi$.
The two walks agree on all labels in $W$. We bound the moments of
their total number of agreements.

\begin{lem}[Conditional agreement]\label{lem:sample}
Fix either range in Theorem~\ref{thm:main}. There is a constant
$0<\delta_1\le1/4$ such that for every $\eta_1>0$ there are
$C,m_0,Q$ with the following property. For $q\ge Q$ in the chosen
range and $m_0\le m\le4q^\beta$, there is a common integer
$0\le n\le Cm$ such that, for every $W\in\F^m$ and $0\le j\le m$,
\begin{equation}\label{eq:sample}
       \E[N^j\mid W]\le
       \big(\min\{e^{\eta_1 m},q^{1-\delta_1}\}\big)^j .
\end{equation}
The list $W$ may have repeated entries.
\end{lem}

\begin{proof}
Fix the list $W$ and let $s$ be its number of distinct labels.
For $s<h\le q$ put $a=h-s$. Fix an ordered list of $a$ distinct labels
outside $W$. Write $p_y=\Pr[Y=y\mid W]$. Given $Y=y$ with $p_y>0$
and the second permutation $\tau$,
agreement on these $a$ labels prescribes the images under $\sigma$
of all $h$ labels. Its conditional probability is at most
$p_h(n)/p_y$, since $\sigma$ and $\tau$ are conditionally independent
and the event prescribing all $h$ images already specifies $Y=y$.
Averaging $1/p_y$ over $Y$ gives the number of possible reveals,
at most $q^s$. Summing over the ordered lists of $a$ labels gives
\begin{equation}\label{eq:fall}
       \E[(N-s)_a\mid W]\le (q-s)_a q^s p_h(n)\le q^h p_h(n).
\end{equation}

We choose $h$ large enough that revealing the first $s$ images costs
only a small fraction of the saving in Proposition~\ref{prop:heat}.
Set $\delta_1=\delta/4$ for the $\delta$ of that proposition.
Choose an integer $K>2+4/\delta$, so $K\delta\ge4$, and put
\[
       h=Km,\qquad
       L=\min\{e^{\eta_1 m/2},q^{1-\delta/2}\}.
\]
For sufficiently large $q,m$ we have $h\le q$, $2h\le L$, and
$8L\le\min\{e^{\eta_1 m},q^{1-\delta_1}\}$. Indeed
$2h\le8Kq^\beta$ with $\beta<1-\delta/2$, and $e^{\eta_1 m/2}$
eventually dominates $2Km$.

Apply Proposition~\ref{prop:heat} with $A_0=4K$ and
$\eta=\eta_1/(4K)$. Increase $m_0$ so that $h=Km\ge h_0$, which lets
us take $C_2=1$. We obtain a single time $n\le C_1h=Cm$, independent
of the list $W$, with
\[
      q\,p_h(n)^{1/h}\le\min\{e^{\eta_1 m/4},q^{1-\delta}\}.
\]
The $h$-th power of the left side is $q^h p_h(n)$. The exponential
bound raised to this power is at most $e^{(\eta_1m/2)(h-m)}$ since
$h\ge2m$. The field-size bound is at most $q^{(1-\delta/2)(h-m)}$
since $(1-\delta)K\le(1-\delta/2)(K-1)$. Thus
$q^h p_h(n)\le L^{h-m}\le L^a$, as $s\le m$ and $L\ge1$.

For $1\le j\le m\le a$ we claim
\begin{equation}\label{eq:moment}
      N^j\le (4L)^j\left(1+\frac{(N-s)_a}{L^a}\right).
\end{equation}
If $N-s\le3L$, then $N\le4L$ since $s\le h\le L$. Otherwise
$N>3L$ and each factor in $(N-s)_a$ is at least $N-h+1>N/2$.
As $a\ge j$, this gives $(N-s)_a/L^a\ge(N/(4L))^j$.
Taking expectations and using~\eqref{eq:fall} gives
$\E[N^j\mid W]\le2(4L)^j\le(8L)^j$, as required. The case $j=0$
is immediate.
\end{proof}

\subsection{Two Prediction Inequalities}

For a real matrix $D$, write $D^*$ for its transpose and
$\|D\|_{\op}$ for its Euclidean operator norm. For two matrices of
the same shape, the Frobenius inner product and norm are given by
$\ip D B_{\HS}=\tr(D^*B)$ and $\|D\|_{\HS}^2=\ip D D_{\HS}$,
where $\tr$ denotes the trace.

Fix an integer $\ell\ge1$. Let $e_X$ denote the standard basis vector
indexed by $X\in\F^\ell$. For a permutation $\rho$ of $\F$, define
the permutation matrix $U_\rho$ by $U_\rho e_X=e_{\rho X}$.
Thus $U_\rho$ acts on column vectors by pushforward, so right
multiplication of a matrix by $U_\rho$ replaces its column $X$
by its column $\rho X$.
We encode the conditional law of the walk by its mean matrix
\[
                    \overline U=\E[U_\sigma\mid W,Y].
\]
The squared Frobenius norm of $\overline U$ is the conditional
expected number of lists on which the two walks agree. Indeed,
$U_\rho U_{\rho'}=U_{\rho\circ\rho'}$ and $U_\rho^*=U_{\rho^{-1}}$,
so conditional independence gives
\[
      \overline U^*\overline U=\E[U_\varphi\mid W,Y],\qquad
      \E\|\overline U\|_{\HS}^2=\E N^\ell ,
\]
since the trace counts ordered lists of fixed points, with repetitions.

\begin{lem}[Prediction inequalities]\label{lem:test}
Suppose the entries of $W$ are independent and uniform. Let $D_W,J_W$
be real matrices of the same shape with columns indexed by $\F^\ell$
and $\E\|D_W\|_{\HS}^2=1$. All matrix families in this lemma may
depend on the list indexing them and on a common finite-valued
random variable independent of $(W,\sigma,\tau)$. Then
\begin{align}
 \left|\E\ip{D_Y U_\sigma}{J_W}_{\HS}\right|^2
     &\le (\E N^\ell)\,\E\|D_Y^*J_W\|_{\HS}^2, \label{eq:test1}\\
 \left|\E\ip{D_Y U_\sigma}{J_W}_{\HS}\right|^2
     &\le \E\ip{J_W}{J_W U_\varphi}_{\HS}. \label{eq:test2}
\end{align}
If $J_W=V_W B_W$ with $\|V_W\|_{\op}\le1$, the right side of
\eqref{eq:test2} may use $B_W$ in place of $J_W$.
\end{lem}

\begin{proof}
Conditioning on $W,Y$ and the auxiliary randomness allows us to
replace $U_\sigma$ by $\overline U$ in the expectation. We can now apply
Cauchy--Schwarz in two ways. Pairing $\overline U$ with $D_Y^*J_W$ gives
\eqref{eq:test1}. For~\eqref{eq:test2}, pair $D_Y$ with
$J_W\overline U^*$. Conditional on $\sigma$, the list $Y=\sigma W$
has independent uniform entries. Thus $\E\|D_Y\|_{\HS}^2=1$, and
cyclicity of trace gives
\[
        \E\|J_W \overline U^*\|_{\HS}^2
        =\E\tr(J_W^*J_W\overline U^*\overline U)
        =\E\ip{J_W}{J_W U_\varphi}_{\HS}.
\]
The last assertion follows from
$\|V_W B_W \overline U^*\|_{\HS}\le\|B_W \overline U^*\|_{\HS}$.
\end{proof}

\subsection{A Spectral Gap for Fixed Lengths}

\begin{prop}[Fixed lengths]\label{prop:fixed}
For each fixed integer $j\ge1$ there are $c_j>0$ and $Q_j$ such that
$g_j\ge c_j$ for every admissible $q\ge Q_j$.
\end{prop}

\begin{proof}
We proceed by induction on $j$. The case $j=1$ follows from $g_1=1$.
Suppose $j\ge2$. By induction, it suffices to consider the case
$g_j<g_{j-1}$ and $g_j\le1/2$. Take the eigenfunction $f$ of
Lemma~\ref{lem:cancel}, normalized so that
$\sum_{x\in\F^j}f(x)^2=q^j$. Write $\lambda=1-g_j$.

We first bound $f$ pointwise. For $q\ge10j$, Lemma~\ref{lem:initial}
and $|z|\le z^2+1$ give, on $\Omega_j$,
\[
       \lambda^{2j}|f(x)|\le \mt_j^{2j}(|f|)(x)
       \le p_j(2j)\sum_y f(y)^2+1\le e^{20j^2}+1 .
\]
Since $\lambda\ge1/2$ and $f$ vanishes on collisions, we have
$|f(x)|\le K_j:=e^{50j^2}$ everywhere.

\paragraph{Separating labels.}
For a tuple $B$ and a label $x$, write $(B,x)$ for their concatenation.
Choose a uniform block $B\in\F^{j-1}$ and an independent affine
map $L(z)=az+c$ with $a,c$ independent uniform field elements.
We allow $a=0$. The probe associated with $(B,L)$ is the function
\[
                       P_{B,L}(x)=f(LB,Lx).
\]
For any distinct $x,y$ we have
\[
           \E_{B,L}\big(P_{B,L}(x)-P_{B,L}(y)\big)^2=2 .
\]
Indeed, when $a\ne0$ we can replace $LB$ by an independent uniform
block, and when $a=0$ the difference is zero for either block. Now
$(Lx,Ly)$ is uniform on $\F^2$, since $(a,c)\mapsto(Lx,Ly)$ is a
bijection. The identity follows by expanding the square, using the
normalization and cancellation in the last coordinate.
Consequently, with $d=1/(4K_j^2)$,
\[
              \Pr\{|P_{B,L}(x)-P_{B,L}(y)|>1\}\ge d ,
\]
since the squared difference is at most $4K_j^2$ everywhere.

\paragraph{Preserving probes.}
When $a\ne0$, the conjugate $L\circ\sigma_1\circ L^{-1}$ has the
law of $\sigma_1$. Indeed, the three shifts in~\eqref{eq:step}
transform from $(a',b',d')$ to $(aa'-c,a^3b',ad'+c)$, a bijective
change of variables. The same holds for the composition of $n$ steps.
For fixed $L$ of nonzero slope and an independent uniform $x$,
$(LB,Lx)$ is uniform on $\F^j$. Conditional on $L$, both probe values
below have second moment one and their product has expectation
$\E[f\,\mt_j^n f]=\lambda^n$ under this product law. Consequently
\begin{equation}\label{eq:persist}
 \E\big(P_{B,L}(x)-P_{\sigma B,L}(\sigma x)\big)^2
           \le 2(1-\lambda^n)\le 2n g_j .
\end{equation}
For fixed nonzero slope the first inequality is an equality, and for
zero slope the difference vanishes.

\paragraph{Comparing two walks.}
Take $u$ independent probes and let $W$ be the concatenation of
their blocks, of length $m=u(j-1)$. Choose the affine maps independently
of $(W,\sigma,\tau)$. Write $P_W(x)\in\R^u$ for the vector of probe
values, using the same maps for $P_Y$. For vectors in $\R^u$ use
the maximum norm $\|\cdot\|_\infty$
and the Euclidean norm $\|\cdot\|_2$. Define
\[
        I_{xy}=\one_{\{\|P_W(x)-P_W(y)\|_\infty\le1\}},
        \qquad H=\E\sum_{x\in\F} I_{x,\varphi x}.
\]
Since $\tau x=\sigma(\varphi x)$ and $\tau W=\sigma W=Y$, we may compare
$P_W(x)$ and $P_W(\varphi x)$ through the common vector $P_Y(\tau x)$.
If $I_{x,\varphi x}=0$, the squared Euclidean distance between the
two vectors exceeds one. The triangle inequality and
$(a+b)^2\le2a^2+2b^2$ therefore give
\[
    1-I_{x,\varphi x}
    \le 2\|P_W(x)-P_Y(\tau x)\|_2^2
       +2\|P_W(\varphi x)-P_Y(\sigma(\varphi x))\|_2^2 .
\]
Summing over $x$ and changing variables $x\mapsto\varphi x$ in the
second term, we get
\[
                    H\ge q(1-8un g_j).
\]
Here we used~\eqref{eq:persist} for each probe and the fact that
$(W,\tau)$ has the same law as $(W,\sigma)$.

For an upper bound on $H$, use $\ell=1$ and form the matrix
$J(z,x)=I_{x,\sigma^{-1}z}$. Then
$\ip{U_\tau}{J}_{\HS}=\sum_x I_{x,\varphi x}$. Conditioning on $W,\sigma$
and the affine maps replaces $U_\tau$ by $\overline U$.
Cauchy--Schwarz therefore yields
\[
   H^2\le \E\|\overline U\|_{\HS}^2\,\E\|J\|_{\HS}^2
        \le \E N\,\big(q+q^2(1-d)^u\big).
\]
Indeed, $\|J\|_{\HS}^2=\sum_{x,y}I_{xy}$ and each distinct pair
survives all $u$ independent probes with probability at most $(1-d)^u$.

\paragraph{Choosing the number of probes.}
Apply Lemma~\ref{lem:sample} in range~\textup{(i)} with
$\beta=0.24$ and $\eta_1=d/(2(j-1))$. Having obtained
$C,m_0,Q$, fix $u$ so that $m\ge m_0$ and $du\ge16$. For sufficiently
large $q$, both $m\le4q^\beta$ and $8e^{\eta_1 m}\le q$ hold.
Choose the time $n\le Cm$ given by the lemma. Then $\E N\le e^{\eta_1 m}$
and $e^{\eta_1 m}(1-d)^u\le e^{-du/2}\le1/8$. Dividing the bound
on $H^2$ by $q^2$ now gives $H^2/q^2\le 1/8+1/8=1/4$. Hence
$H\le q/2$. The lower bound implies $1\le16un g_j$, so
\[
                       g_j\ge\frac{1}{16u(Cm+1)} .
\]
This constant depends only on $j$. Taking its minimum with $1/2$
and the induction bound at $j-1$ completes the proof.
\end{proof}

\section{Comparing a Function with Its Correlations}\label{sec:matrix}

Fix a strict drop at length $k=b+\ell$ with $b,\ell\ge1$. Use the
eigenfunction $f$ of Lemma~\ref{lem:cancel} at $\lambda=1-g_k$,
normalized by $\E_{x\in\F^k}f(x)^2=1$. Its average in any coordinate
is zero. We therefore
cannot obtain a useful function of fewer variables simply by averaging
out coordinates of $f$. We will instead compare two evaluations of $f$
that have some of their inputs in common.

\subsection{A Table of Choices}
Take a list $W=(w_{i,0},w_{i,1})_{1\le i\le b}$ of $m=2b$ independent
uniform labels. Each row $u\in\{0,1\}^b$ selects one label from each
pair. For a column $X\in\F^\ell$, concatenate the selected labels
$W_u$ and $X$ to form the argument of $f$. Set
\begin{equation}\label{eq:table}
 W_u=(w_{1,u_1},\ldots,w_{b,u_b}),\qquad
 D_W(u,X)=\frac{f(W_u,X)}{\sqrt{2^b q^\ell}} .
\end{equation}
For example, two pairs $(a,a')$ and $(c,c')$ give rows $(a,c)$,
$(a,c')$, $(a',c)$ and $(a',c')$. Averaging over $a$ erases exactly
the first two rows by Lemma~\ref{lem:cancel}.

The normalization in~\eqref{eq:table} lets us work with averages over
the list $W$.
For any matrix family $B=(B_W)_W$ write
$\|B\|^2=\E_W\|B_W\|_{\HS}^2$. Products and powers of families are
taken at each fixed $W$. Define the positive semidefinite square roots
of the row and column Gram matrices by
\[
             R_W=(D_WD_W^*)^{1/2},\qquad Z_W=(D_W^*D_W)^{1/2}.
\]
Since each selected row has the product law and the two Gram matrices
have trace $\|D_W\|_{\HS}^2$, we have $\|D\|^2=\|R\|^2=\|Z\|^2=1$.
For a permutation $\rho$ of $\F$, align the column indices under
relabeling by writing
\[
 D^\rho_W=D_{\rho W}U_\rho,\qquad R^\rho_W=R_{\rho W},\qquad
 Z^\rho_W=U_\rho^* Z_{\rho W}U_\rho .
\]
In particular, $D^\rho_W(u,X)=f(\rho W_u,\rho X)/\sqrt{2^bq^\ell}$.
Since $U_\rho$ is orthogonal, the roots of $D^\rho_W$ are exactly
$R^\rho_W,Z^\rho_W$ by uniqueness of the positive semidefinite square
root. Use the same relabeling rules for any family $B$ of the
corresponding type. For a uniform permutation $\rho$ and an independent
step $\sigma_1$ as in~\eqref{eq:step}, define
\[
  \Pi B=\E_\rho B^\rho,\qquad
  \En(B)=\tfrac12\E_{\sigma_1}\|B^{\sigma_1}-B\|^2 .
\]
Here $\Pi$ is the orthogonal projection onto invariant families, since
the relabelings form a group of isometries. The eigenfunction equation
on $\F^k$ gives $\E_{\sigma_1}D^{\sigma_1}=\lambda D$ entrywise.
Expanding the square gives $\En(D)=(1-\lambda)\|D\|^2=g_k$.

\subsection{A Weighted Comparison of the Two Square Roots}

The following lemma lets us bound the energies of $R$ and $Z$
simultaneously. We use the symmetric block matrix associated with
$D$, as in Kittaneh's proof of the unweighted
inequality~\cite[Theorem~2]{kittaneh}. The freedom to use different
weights for the two roots will be important in Section~\ref{sec:end}.

\begin{lem}[Weighted comparison]\label{lem:roots}
Let $D,D'$ be real matrices of the same shape with respective
roots $R,Z$ and $R',Z'$. If $r,s>0$ and $rs\ge1$, then
\begin{equation}\label{eq:weightedroots}
    2\ip D{D'}_{\HS}\le r\ip R{R'}_{\HS}+s\ip Z{Z'}_{\HS}.
\end{equation}
In particular,
\begin{equation}\label{eq:roots}
 \|R-R'\|_{\HS}^2+\|Z-Z'\|_{\HS}^2\le2\|D-D'\|_{\HS}^2,
\end{equation}
and $\En(R)+\En(Z)\le2g_k$ for the table~\eqref{eq:table}.
\end{lem}

\begin{proof}
Put $A=\left(\begin{smallmatrix}0&D\\D^*&0\end{smallmatrix}\right)$
and write $\diag(R,Z)$ for the block diagonal matrix with blocks $R,Z$.
Since $|A|=(A^2)^{1/2}=\diag(R,Z)$ and $|A|+A$ is positive
semidefinite, both matrices
\[
       \begin{pmatrix}R&D\\D^*&Z\end{pmatrix},\qquad
       \begin{pmatrix}r^2R'&-rD'\\-r(D')^*&Z'\end{pmatrix}
\]
are positive semidefinite. For the second matrix we applied the same
construction to $D'$ and multiplied on both sides by
$\diag(-r\Id,\Id)$. The trace of a product of positive semidefinite
matrices $M,N$ is nonnegative since it equals
$\tr(M^{1/2}NM^{1/2})$. Taking the trace of the product above gives
\[
       2r\ip D{D'}_{\HS}\le r^2\ip R{R'}_{\HS}+\ip Z{Z'}_{\HS}.
\]
Divide by $r$ and use $\ip Z{Z'}_{\HS}\ge0$ and $1/r\le s$.
For $r=s=1$, expanding squares and using the equality of the
Frobenius norms of a matrix and each of its roots gives~\eqref{eq:roots}.
Apply this to $D_W,D^{\sigma_1}_W$, average over $W,\sigma_1$, and divide by
two to get the energy bound.
\end{proof}

\subsection{The Number of Labels Used by a Matrix}\label{sec:cost}

Let $I=\{1,\ldots,b\}\times\{0,1\}$ index the $m=2b$ entries of $W$.
Write $E_i$ for averaging over just the entry at $i\in I$. We measure
the dependence of a matrix $B$ on the labels in $W$ by
\[
                d(B)=\sum_{i\in I}\|B-E_i B\|^2 .
\]
To see why this is useful, consider the Efron--Stein decomposition
on a product space~\cite[Ch.~8]{odonnell}, applied entrywise. For
$J\subseteq I$, let $B_J$ denote the component indexed by the
positions in $J$. Like $B$, this is a family evaluated at lists $W$.
Explicitly,
\[
   B_J=\prod_{i\in J}(\Id-E_i)\prod_{i\notin J}E_i B,\qquad
   B=\sum_{J\subseteq I}B_J .
\]
The projections commute, and different summands are orthogonal.
A relabeling commutes with every $E_i$, so the energies add as well
and the components of $\Pi B$ are $\Pi B_J$. Furthermore,
\[
            d(B)=\sum_{J\subseteq I}|J|\,\|B_J\|^2 ,
\]
because $B-E_i B$ consists of the terms with $i\in J$. For $B=R,Z$
the weights $\|B_J\|^2$ sum to one. Thus $d(B)$ is the average number
of labels from $W$ needed to evaluate a component.

A scalar entry of $R_J$ uses at most $|J|$ labels. For $Z_J$ we must
also count the two column indices, each a list of $\ell$ labels.
We call the resulting upper bound the \emph{cost} of the component.
Writing $n_R=0$ and $n_Z=2\ell$, the cost and its mean are
\[
         j_B(J)=|J|+n_B,\qquad
         \sum_J j_B(J)\|B_J\|^2=d(B)+n_B .
\]

\begin{lem}[Energy at a given cost]\label{lem:cost}
Let $B=R$ or $Z$ and suppose $2k\le q$. If $j=j_B(J)\ge1$, then
\[
       \En(B_J)\ge g_j\big(\|B_J\|^2-\|\Pi B_J\|^2\big).
\]
A component of cost zero is invariant. Consequently, suppose $L$ is a
nonincreasing affine function and $\xi,\zeta\ge0$. If $L(j)\le2$ for
$0\le j\le2k$ and $\xi L(j)\le g_j+\zeta$ for $1\le j\le2k$ at
integer arguments, then
\begin{equation}\label{eq:linecost}
       \En(B)+\zeta\ge
       \xi\big(L(d(B)+n_B)-2\|\Pi B\|^2\big).
\end{equation}
\end{lem}

\begin{proof}
Treat the two column indices of $Z_J$ as additional label arguments.
Their Frobenius sum is the uniform average over those arguments
multiplied by $q^{2\ell}$ on both sides. For $R_J$ fix the two row
indices and sum after applying the scalar estimate.

For $j\ge1$, partition assignments to the $j$ label arguments by
their equality patterns. Each part is a uniform copy of $\Omega_s$
for some $1\le s\le j$. A uniform permutation sends any given
assignment uniformly over its part, so $\Pi$ averages on that part.
Apply~\eqref{eq:poin} with $g_s\ge g_j$ and sum with the corresponding
weights. This proves the first assertion.

Write $M_J=\|B_J\|^2$ and $P_J=\|\Pi B_J\|^2$. Since $M_J\ge P_J$,
for $j\ge1$ we have
\[
 \begin{aligned}
  \En(B_J)+\zeta M_J
  &\ge (g_j+\zeta)(M_J-P_J)+\zeta P_J\\
  &\ge \xi L(j)(M_J-P_J)
   \ge \xi\big(L(j)M_J-2P_J\big).
 \end{aligned}
\]
The last step uses only $L(j)\le2$. When $j=0$, every entry is
constant under relabeling, so $M_J=P_J$ and the final bound still holds.
Sum over $J$, using orthogonality, $\sum_J M_J=1$ and the affinity
of $L$, to obtain~\eqref{eq:linecost}.
\end{proof}

\subsection{Resampling One Label}

The row and column roots depend on the same $2b$ labels. We can pay
different weights for their dependence because they come from the
same matrix.

\begin{lem}[Weighted dependence]\label{lem:short}
For $s,s_R,s_Z>0$ with $s_Rs_Z\ge s^2$,
\begin{equation}\label{eq:short}
    s_R d(R)+s_Z d(Z)\le 2sb+2b(s_R+s_Z-2s).
\end{equation}
\end{lem}
\begin{proof}
Averaging $D$ over one label erases the half of the rows that use it,
by Lemma~\ref{lem:cancel}, and leaves all other rows unchanged.
Each row contributes the same expected squared norm. Hence
$\|E_iD\|^2=1/2$ for every $i$ and $d(D)=b$.

Let $W'$ be obtained from $W$ by independently resampling its $i$th
entry. For any of our matrices $B$, conditional independence gives
$\E\ip{B_W}{B_{W'}}_{\HS}=\|E_i B\|^2$.
Apply~\eqref{eq:weightedroots} to $D_W,D_{W'}$ with weights
$s_R/s,s_Z/s$ and take expectations to obtain
\[
         2s\|E_iD\|^2\le s_R\|E_i R\|^2+s_Z\|E_i Z\|^2 .
\]
Substitute $\|E_i B\|^2=1-\|B-E_i B\|^2$ and sum over all $2b$
positions to obtain~\eqref{eq:short}.
\end{proof}

For equal weights the two mean costs sum to at most $2b+2\ell=2k$.
This alone would allow equality in the comparison at length $k$.
We will give the row root slightly more weight, since it has no
column indices to pay for.

\section{Bounding the Invariant Correlations}\label{sec:pred}

The energy estimate of Lemma~\ref{lem:cost} loses the parts of the
two roots that are invariant under every relabeling. Write
\[
             r_R=\|\Pi R\|^2,\qquad r_Z=\|\Pi Z\|^2.
\]
Our goal is to show that both quantities are small when $g_k$ is small
and the table dimensions are chosen as in Section~\ref{sec:end}.
We use the same experiment as for fixed lengths. We reveal the image of
the list $W$ and compare two walks consistent with this information.

The two estimates below have different uses. The row estimate improves
as the number $b$ of pairs increases, but pays a factor of $q$ for each
column coordinate after the first. The column estimate improves as
the number $\ell$ of column coordinates increases. We will choose
$\ell$ in Section~\ref{sec:end} to make both estimates small.

\begin{prop}[Prediction at growing lengths]\label{prop:pred}
Fix the constants $\delta_1,C,m_0,Q$ of Lemma~\ref{lem:sample} for
$\eta_1=1/1000$. Suppose $q\ge Q$ is in the chosen range and
$g_k<g_{k-1}$. Write $k=b+\ell$ with $1\le\ell\le2b$,
$m_0\le2b\le4q^\beta$ and $100k^2\le q$. Let $0<\theta\le1$ satisfy
$2k\le q\theta^2$ and $q^{1-\delta_1}\le q\theta^2$.
For the table~\eqref{eq:table} and $\lambda=1-g_k$ there is an
integer $0\le n\le 2Cb$ such that
\begin{equation}\label{eq:pred}
 \begin{aligned}
      (\lambda^n r_R)^2&\le 4(2/3)^b q^{\ell-1}e^{2b/1000},\\
      (\lambda^n r_Z)^2&\le 4(4\theta)^\ell .
 \end{aligned}
\end{equation}
\end{prop}

\begin{proof}
Set $m=2b$ and take the time $n$ supplied by Lemma~\ref{lem:sample}.
Use the experiment of Section~\ref{sec:agree} with this list $W$.
Thus $\sigma$ is the composition of $n$ steps, $\tau$ is a second
draw conditional on $W$ and $Y=\sigma W$, and $N$ counts the fixed
points of $\varphi=\sigma^{-1}\tau$.
Since $N^\ell\le q^{\ell-1}N$ and $\ell\le m$, we have
\begin{equation}\label{eq:twomom}
    \E[N^\ell\mid W]\le q^{\ell-1}e^{2b/1000},\qquad
    \E[N^\ell\mid W]\le (q\theta^2)^\ell .
\end{equation}

\paragraph{Correlations under uniform relabeling.}
For $x,y\in\F^k$ and a uniform permutation $\rho$ of the field, let
$F(x,y)=\E_\rho[f(\rho x)f(\rho y)]$. In set operations we identify
a tuple with its set of entries. We claim that, for $a\ge2k/q$,
\begin{equation}\label{eq:slot}
              |F(x,y)|\le 2a^{|y\setminus x|}.
\end{equation}
We may assume both tuples have distinct entries, since otherwise the
correlation vanishes. Cauchy--Schwarz gives $|F(x,y)|\le q^k/(q)_k\le2$.
Indeed, under independent sampling the probability of a repetition is
at most $\binom{k}{2}/q$. This proves the case $j=|y\setminus x|=0$.

For $j>0$ fix $z\in y\setminus x$ and let $y(z\to v)$ denote $y$ with
$z$ replaced by $v$. Summing $F(x,y(z\to v))$ over all $v$ gives zero
by Lemma~\ref{lem:cancel}. Repetitions contribute zero, and all choices
outside $x\cup(y\setminus\{z\})$ give the same correlation by
relabeling. Therefore
\[
       (q-k-j+1)F(x,y)=-\sum_{v\in x\setminus y} F(x,y(z\to v)).
\]
There are $j$ terms on the right, each with one fewer new label.
Since $j/(q-k-j+1)\le2k/q$, induction proves~\eqref{eq:slot}.

\paragraph{Two tests for the same eigenfunction.}
For each $W$, take the polar decomposition $D_W=R_WV_W=V_WZ_W$
by matching the singular vectors for positive singular values and
setting $V_W$ to zero on the kernel of $D_W$. Equivalently,
$V_W=R_W^\dagger D_W=D_WZ_W^\dagger$, where $\dagger$ inverts the
positive eigenvalues and leaves zero eigenvalues at zero. In particular
$\|V_W\|_{\op}\le1$, $D_WV_W^*=R_W$ and $V_W^*D_W=Z_W$.

Let $\rho$ be uniform and independent of $(W,\sigma,\tau)$.
Use $J_W=R^\rho_W V_W$ in~\eqref{eq:test1} and $J_W=V_W Z^\rho_W$
in~\eqref{eq:test2}, with the average over $W$ in both inequalities.
For fixed $W$ the eigenfunction equation gives
$\E_\sigma[D_Y U_\sigma\mid W]=\lambda^n D_W$. Also, suppressing
the subscript $W$, we have
\[
     \ip D{R^\rho V}_{\HS}=\ip R{R^\rho}_{\HS},
     \qquad \ip D{VZ^\rho}_{\HS}=\ip Z{Z^\rho}_{\HS}
\]
pointwise. Averaging over $W,\rho$ gives $r_R,r_Z$, respectively,
since $\Pi$ is an orthogonal projection. The two left sides of the
prediction inequalities are thus precisely the left sides of~\eqref{eq:pred}.

\paragraph{The row bound.}
Dropping the contraction $V_W$ from the right of $D_Y^*R^\rho_W V_W$
and expanding the squared Frobenius norm gives
\[
 \E\|D_Y^*J_W\|_{\HS}^2
       \le\E\ip{R_Y^2}{(R^\rho_W)^2}_{\HS}
       =\|\Pi(R^2)\|^2 .
\]
Indeed, holding $W,\sigma$ fixed, averaging in $\rho$ gives
$(\Pi(R^2))_W=(\Pi(R^2))_Y$ because $Y=\sigma W$ is a relabeling of
$W$. Now $Y$ has the law of $W$ and $\Pi$ is an orthogonal projection.

For rows $u,v$, the corresponding entry of $(\Pi(R^2))_W$ is
\[
            2^{-b}\E_X F\big((W_u,X),(W_v,X)\big),
\]
where $X$ is a uniform column. This follows by changing the common
column index to $\rho X$ in the Gram matrix. Choose $u,v$ independently
and uniformly. Let $J_0$ count the positions where $v$ selects the other
member of its pair and that label lies outside $(W_u,X)$. If both tuples
are valid, this counts exactly the new labels. Otherwise the correlation
is zero. In the squared Frobenius norm, the factor $2^{-2b}$ turns
the sum over row pairs into an average. Cauchy--Schwarz in $X$
and~\eqref{eq:slot} with $a=1/5\ge2k/q$ give
\[
            \|\Pi(R^2)\|^2\le4\E_{W,u,v,X}(1/5)^{2J_0}
                            \le4(2/3)^b .
\]
For the last inequality condition on $u,W_u,X$. The unused members of
the pairs are independent uniform labels, and the row choices in $v$
are independent. Each position is counted with probability at least
$(1-k/q)/2$, so its expected factor is at most
$1-(1-k/q)(1-1/25)/2\le2/3$.
Combining this with~\eqref{eq:test1} and the first bound
in~\eqref{eq:twomom} proves the row estimate.

\paragraph{The column bound.}
By the last assertion of Lemma~\ref{lem:test} we may drop the factor
$V_W$ from $J_W=V_W Z^\rho_W$. Thus~\eqref{eq:test2} gives
\[
       (\lambda^n r_Z)^2
       \le\E\ip{Z^\rho_W}{Z^\rho_W U_\varphi}_{\HS}
       =\E\ip{D^\rho_W}{D^\rho_W U_\varphi}_{\HS},
\]
where the equality uses $(Z^\rho_W)^2=(D^\rho_W)^*D^\rho_W$.
For fixed $W,\varphi$, averaging over $\rho$ gives the average of
$F((W_u,X),(W_u,\varphi X))$ over a uniform row $u$ and column $X$.

To bound this average, give any list $X$ the weight
\[
    w_\varphi(X)=\one_{\{X\text{ has distinct entries}\}}\,
                   \theta^{|X\cup\varphi X|}.
\]
If the two tuples are valid, the new labels in the second tuple
number $|X\cup\varphi X|-\ell$. If either is invalid, the correlation is
zero. Since $2k/q\le\theta^2\le\theta$,~\eqref{eq:slot} gives
\[
       |F((W_u,X),(W_u,\varphi X))|\le 2\theta^{-\ell} w_\varphi(X).
\]

We sum these weights by adjoining one entry at a time. Given a
partial list $X'$ of length $i<\ell$, there are at most $N+2i$
choices of $z$ in
\[
               \{x:\varphi x=x\}\ \cup\ \varphi X'\ \cup\ \varphi^{-1}X'.
\]
For these choices the weight cannot increase. For each other choice,
either $z$ repeats a label or $z,\varphi z$ are distinct and both
lie outside $X'\cup\varphi X'$. Indeed, $\varphi z\in\varphi X'$
would imply $z\in X'$. A repeated label gives weight zero, and
two new labels multiply the weight by $\theta^2$.
Starting from the empty list this gives
\[
           \sum_{X\in\F^\ell}w_\varphi(X)
                \le (N+2\ell+q\theta^2)^\ell .
\]
Put $B=q\theta^2$. We have $2\ell\le B$, so
$N+2\ell+B\le4\max\{N,B\}$. By the second bound
in~\eqref{eq:twomom},
\[
 \begin{aligned}
      (\lambda^n r_Z)^2
      &\le 2(q\theta)^{-\ell}\E(N+2\ell+B)^\ell\\
      &\le 2\left(\frac4{q\theta}\right)^\ell
                 \big(\E N^\ell+B^\ell\big)\le 4(4\theta)^\ell .
 \end{aligned}
\]
This proves the second estimate at the same time $n$ as the first.
\end{proof}

\section{Closing the Comparison}\label{sec:end}

A component of either square root can use more than $k$ labels, even
though the original function uses only $k$. This prevents us from
applying an induction hypothesis at every component. We instead
compare the gaps at all lengths to the same decreasing function. At
the length where the comparison is tight we will use two different
lines lying below this function.

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
Fix either of the two ranges and the constants in
Proposition~\ref{prop:pred}. We first choose the dimensions of our
table so that the two invariant masses are small whenever the gap is
small. Put
\[
        \gamma=\frac{\delta_1}{100000},\qquad
        a=\min\{1/2,1-e^{-\gamma/(C+1)}\}>0 .
\]
Choose an integer $k_0\ge\max\{4,m_0,40000/(\gamma/4)^4\}$. For
$k\ge k_0$ this gives $40000k^3\le(\gamma k/4)^4\le e^{\gamma k}$.
We assume $q\ge Q$ and $\log q\ge1200+16/\delta_1$.

\paragraph{Choosing the dimensions.}
Suppose $k_0\le k\le 2q^\beta$, $g_k<g_{k-1}$ and $g_k<a$.
Take
\[
       \ell=\left\lceil\frac{k}{1000\log q}\right\rceil,\qquad
       b=k-\ell,\qquad \theta=q^{-\delta_1/2}.
\]
Since $k\ge4$ and $\log q\ge1$, we have
$1\le\ell\le 1+k/1000\le k/2$. Thus $m_0\le k\le 2b\le4q^\beta$.
As $k\le2q^{1/3}$ and $\delta_1\le1/4$, the restriction on $\log q$
implies $100k^2\le q$ and $2k\le q^{1-\delta_1}=q\theta^2$.
The point of the ceiling is that it gives both
\[
        (\ell-1)\log q\le k/1000,\qquad
        \ell\log q\ge k/1000 .
\]
The first inequality controls the row estimate and the second controls
the column estimate. Indeed, using $2/3\le e^{-1/3}$ and
$4\le q^{\delta_1/4}$ we obtain
\begin{align*}
  4(2/3)^b q^{\ell-1}e^{2b/1000}
       &\le 4e^{-b/3+k/1000+2b/1000}\le4e^{-6\gamma k},\\
  4(4\theta)^\ell
       &\le4e^{-\delta_1\ell\log q/4}\le4e^{-6\gamma k}.
\end{align*}
On the other hand $\lambda=1-g_k\ge e^{-\gamma/(C+1)}$. For every
$n\le2Cb$ we thus have $\lambda^n\ge e^{-2\gamma k}$. Taking square roots
in~\eqref{eq:pred} shows that each of $r_R,r_Z$ is at most
$2e^{-\gamma k}\le1/(20000k^3)$. In particular,
\begin{equation}\label{eq:small}
                 r_R+r_Z\le\frac{1}{10000k^3}.
\end{equation}

\paragraph{Choosing a length at which to compare.}
By Proposition~\ref{prop:fixed}, increasing the field-size threshold
if necessary, we have $g_{k_0}\ge u_0$ for a constant $u_0>0$.
Let $r_0=\min\{a,u_0\}$ and $\zeta=r_0/16$. We prove that
$g_j\ge\zeta$ for every $1\le j\le q^\beta$.
Suppose instead that $g_{j_0}<\zeta$ at such a length $j_0$. Put
\[
       T=2q^\beta,\qquad
       w(j)=1-\frac jT+\frac1{1+j}-\frac1{1+T}.
\]
This function is strictly decreasing, positive below $T$ and
nonpositive thereafter. It is at least $1/2$ on $[0,T/2]$ and at
most two on $[0,\infty)$. Since $T\le q$, choose an integer $1\le k<T$
minimizing the ratio and denote its minimum by
\[
                    \xi=\frac{g_k+\zeta}{w(k)}.
\]
The addition of $\zeta$ ensures $\xi>0$. Comparing with $j_0$ gives
$\xi<4\zeta$ and hence $g_k<8\zeta<r_0$. Monotonicity of the gaps
implies $k>k_0$. Minimality gives
\begin{equation}\label{eq:profile}
                    \xi w(j)\le g_j+\zeta\qquad(1\le j\le q),
\end{equation}
including $j\ge T$ by the sign of $w(j)$. Since equality holds at $k$
and $w(k-1)>w(k)$, we have $g_{k-1}>g_k$. We can therefore form
the table at this length with the dimensions chosen above and apply
\eqref{eq:small}.

\paragraph{Two supporting lines.}
We want a steeper line for the row root than for the column root.
The fact that costs take integer values gives us this freedom.
Define
\[
       s=\frac1T+\frac1{(1+k)^2},\qquad
       u=\frac1{8(1+k)^3},\qquad v=\frac{u}{8(1+k)} .
\]
For every integer $j\ge0$ and $|\Delta|\le2u$ we have
\begin{equation}\label{eq:support}
             w(k)+(s+\Delta)(k-j)\le w(j).
\end{equation}
Indeed, the difference between $w(j)$ and the tangent at $k$ is
\[
       w(j)-w(k)-s(k-j)=\frac{(j-k)^2}{(1+j)(1+k)^2}.
\]
When $j\ne k$, the bound $|j-k|\ge1$ implies
$1+j\le4(1+k)|j-k|$. Thus the difference is at least $2u|j-k|$.
At $j=k$ the two sides of~\eqref{eq:support} coincide.

Take
\[
      s_R=s+v+u,\qquad s_Z=s+v-u,\qquad
      L_B(j)=w(k)+s_B(k-j)\quad(B=R,Z).
\]
Both lines satisfy~\eqref{eq:support} since $0<v\le u$.
The common increment $v$ ensures that we can use
Lemma~\ref{lem:short}. Indeed, $s\ge8(1+k)u$ implies $s_R,s_Z>0$
and $sv\ge u^2$, so
\[
                  s_Rs_Z=(s+v)^2-u^2\ge s^2 .
\]

\paragraph{The strict improvement.}
Since $2k\le q$,~\eqref{eq:profile} and~\eqref{eq:support} give
$\xi L_B(j)\le g_j+\zeta$ for $1\le j\le2k$ and $L_B(j)\le w(j)\le2$
for $0\le j\le2k$ at integer $j$. Both lines are decreasing.
Apply~\eqref{eq:linecost} to $R$ and $Z$. Add the two
inequalities, use $\En(R)+\En(Z)\le2g_k$, and divide by $\xi>0$.
The equality $g_k+\zeta=\xi w(k)$ gives
\begin{equation}\label{eq:upper}
     s_R(k-d(R))+s_Z(k-2\ell-d(Z))\le2(r_R+r_Z).
\end{equation}
By Lemma~\ref{lem:short} the left side is at least
\begin{align*}
      s_R k+s_Z(k-2\ell)-2sb-2b(s_R+s_Z-2s)
       &=2\ell u-2bv\\
       &\ge u ,
\end{align*}
where we used $k=b+\ell$, $\ell\ge1$ and $bv\le u/8$.
But~\eqref{eq:small} bounds the right side of~\eqref{eq:upper}
by $1/(5000k^3)$, strictly less than $u=1/(8(1+k)^3)$.
This contradiction proves Proposition~\ref{prop:gap}, and hence
Theorem~\ref{thm:main}.
\end{proof}

\section{Lean Formalization}\label{sec:lean}

The companion project~\cite{lean} uses Lean~4.24.0 and Mathlib~4.24.0.
It proves Proposition~\ref{prop:gap} and Theorem~\ref{thm:main}. In the namespace
\code{MiMC.Envelope}, $\alpha$ denotes the field, and
$\text{\code{Fin k}}\hookrightarrow\alpha$ represents $\Omega_k$.
The declarations \code{twoRounds\_apply} and \code{cubicStep\_apply}
give the maps in~\eqref{eq:energy} and~\eqref{eq:step}. In the latter,
the inverse cube is $z\mapsto z^{(2q-1)/3}$, since $2q-1=2(q-1)+1$.

The formal proof starts with the Poincar\'e constant \code{g} for
functions of a permutation depending on at most $k$ specified images.
Section~\ref{sec:tv} identifies this constant with $g_k$ for $1\le k\le q$.
The formal proof only needs the direction
$\text{\code{g}}\le 1-\text{\code{squaredSingular}}$, established by
\code{comparison\_to\_singular} via \code{tuple\_gap}.
In \code{squaredSingular} the zero function contributes the quotient
zero, which does not affect the supremum in~\eqref{eq:gap}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.375\linewidth}%
                  >{\raggedright\arraybackslash}p{.585\linewidth}@{}}
\toprule
Part of the proof & Lean modules\\
\midrule
Two rounds and symmetrization
    & \code{MiMCLongLists}, \code{KernelA}, \code{TupleGapA}, \code{SingularA}\\
Eigenfunction at a strict drop
    & \code{GapA}, \code{AttainA}, \code{EigenA}, \code{LiftA}, \code{SlowA}\\
Incidences and auxiliary offsets
    & \code{IncA}, \code{TentA}, \code{TentAExtension}\\
Spreading in linear time
    & \code{InitialA}, \code{HeatStepA}, \code{HeatParamsA}, \code{HeatIterA}\\
Conditional agreement
    & \code{PredictAPosterior}, \code{PosteriorA}, \code{SampleFromHeatA}\\
Fixed lengths
    & \code{SupA}, \code{PredictAFixed}, \code{FixedLengthsA}\\
Gram matrices and dependence
    & \code{EraseADilation}, \code{EraseARoot}, \code{EraseASplit}, \code{EraseA}\\
Row and column estimates
    & \code{RelCorA}, \code{PredictARow}, \code{PredictAColumn}, \code{MeansA}\\
Comparison at the minimizing length
    & \code{MinA}, \code{GrowParamsA}, \code{EraseALines}, \code{CloseA}, \code{ShortListsA}\\
Uniform contraction
    & \code{TheoremA}\\
Round bounds
    & \code{MiMCRounds} (separate supplement)\\
\bottomrule
\end{tabular}
\end{center}

The declaration \code{slow\_exists} gives a function satisfying
\code{SlowA}, including cancellation, zero extension and squared
mass $q^k$. For Proposition~\ref{prop:heat}, \code{heat\_iter} gives
the large-$h$ assertion and \code{initialA} covers the remaining
lengths. The declaration \code{sample\_from\_heat} supplies the same
time for all lists of a given length, as in Lemma~\ref{lem:sample}.

\paragraph{Matrix normalization.}
For the table in~\eqref{eq:table}, the formalization uses $t$ for
$\ell$ and sums over all $W$ with unscaled entries $f(W_u,X)$.
Dividing the squared masses of the table and its roots by
$q^{2b}2^b q^\ell$ gives our normalization. The formal proof splits
a family successively into $E_iB$ and $B-E_iB$, yielding the
decomposition in Section~\ref{sec:cost}. Lemma~\ref{lem:test} collects
the two estimates used in \code{predict\_row} and \code{predict\_col}.
In \code{RootLoss}, the entries \code{mass}, \code{row} and \code{col}
are the unnormalized squared masses of the table and the two invariant
projections. Dividing \code{row} and \code{col} by \code{mass} gives
$r_R$ and $r_Z$. The declaration \code{predict\_loss}
then gives~\eqref{eq:pred} after division by $\text{\code{mass}}^2$.

The declarations \code{theorem\_A\_general} and \code{theorem\_A}
give range~\textup{(i)} and the combined ranges, respectively.
The latter spells out the disjunction in \code{RangeA}, with the subgroup
condition in~\eqref{eq:sub}. The declaration \code{theorem\_A\_energy}
gives~\eqref{eq:energy}. These theorems give some $c>0$. Replacing
$c$ by $\min\{c,1/2\}$ gives the convention $0<c<1$ used here.

\paragraph{Round bounds.}
The supplementary file \href{https://github.com/apelecan/mimc-spectral-gap/blob/5120a0d46a3f2fd2b80ff3fa29a3865bb161768c/MiMCRounds.lean}{\code{MiMCRounds.lean}} imports \code{TheoremA}.
In \code{BlockMixing}, \code{test} averages observables and \code{push}
is its adjoint on mass functions. Iterating \code{push} from a point
mass defines \code{law}. Here \code{energy} means a sum of squares,
whereas $\En$ in~\eqref{eq:poin} is a Dirichlet form. The declaration
\code{tv\_bound} controls the error after a given number of blocks.
The results \code{tv\_pair} and \code{tv\_succ} extend the bound for
pairs of rounds to any round count as in Lemma~\ref{lem:tv}.

In \code{MiMC.Envelope}, \code{roundOn} applies a single cubic round
with one key shared by all coordinates. The declaration \code{mimc\_pairs}
uses \code{theorem\_A\_energy} to prove sufficiency
of~\eqref{eq:explicit}. The declarations \code{mimc\_rounds\_general},
\code{mimc\_rounds} and \code{mimc\_rounds\_all\_fields} give
part~\textup{(i)}, the combined ranges and the all-field assertion
of Theorem~\ref{thm:main}, respectively. Each conclusion holds for
every starting injection, which is equivalent to the maximum
in~\eqref{eq:tv}.

\paragraph{Acknowledgments.}
OpenAI's ChatGPT and Codex assisted in developing the mathematical
argument, writing the Lean formalization and preparing the manuscript.

\clearpage
\phantomsection

\end{document}